\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor,pict2e}
\definecolor{turn}{HTML}{006C6A}
\definecolor{back}{HTML}{AE4824}
\usepackage[hcentering,width=150mm,height=233mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{deep}{HTML}{123F59}
\definecolor{citegreen}{HTML}{005C5A}
\hypersetup{pdftitle={Sharp inradii and the first zeros of complex divisor sums},pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers XLI},colorlinks=true,citecolor=citegreen,urlcolor=citegreen,linkcolor=deep}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathcal P}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}

\DeclareMathOperator{\Log}{Log}

\begin{document}
\title[Inradii and zeros of divisor sums]{Sharp inradii and the first zeros\\ of complex divisor sums}
\author{Rui Hao}
\newcommand{\clo}{\mathcal S}
\date{}
\dedicatory{\upshape This is the forty-first paper in the series \emph{Complex Geometry of Integers}.}
\begin{abstract}
Write $\sigma_s(n)=\sum_{d\mid n}d^s$ and $s_0=-a+i\pi/L$.
For fixed $a>1$ we determine, including the leading constant, the
largest radius of a disk about $1$ in the closure of the values
$\sigma_{s_0}(n)$ as $L\to\infty$. The answer is unchanged for
squarefree integers. We also minimize $\log n$ subject to the
existence of a simple zero of $\sigma_s(n)-1-n^s$ within $L^{-3}$
of $s_0$. The minimum is asymptotic to $\pi L e^{aL/2}$ for
$0<a<1$ and to $aLe^{aL}$ for $a\ge1$. Restriction to
$n=Q^2+4$ with $Q$ prime and $Q\equiv3\bmod4$ preserves these
orders of magnitude. Two finite examples illustrate a full turn
and cancellation without a turn.
\end{abstract}
\maketitle
\noindent\textbf{\color{deep}Two ways for a divisor sum to vanish.}
Write $D_n(s)=\sigma_s(n)-1-n^s$.
For distinct primes $q_1,\ldots,q_m$ with product $n$, set
$P_j(s)=\prod_{h=1}^j(1+q_h^s)$. Then $D_n(s)=0$ exactly when
$P_m(s)=1+n^s$. We seek a zero within $L^{-3}$ of $c=-a+\ii\pi/L$.

\smallskip
\noindent\textbf{\color{turn}A. One full turn.}
Take the twelve primes $q\equiv1\bmod4$ in $[1009,1129]$.
Set $X=1066$, $L=\frac{12}{7}\log X$ and
$a=-\log(2\sin(\pi/12))/\log X\approx0.09445$.
Then $1+X^c=e^{\ii\pi/6}$. Each factor turns the product by about
$30^\circ$, so the twelve factors take it once around the origin.

\smallskip
\noindent\textbf{\color{back}B. Cancellation after a half-turn.}
Take $p=1009$ followed by the hundred primes $q\equiv1\bmod4$
in $[99809,101977]$. Set $a=1$ and $L=\log100$.
Since $q/p\approx100$, we have $(q/p)^c\approx100^c=-1/100$.
The hundred smaller terms nearly cancel the first.

\smallskip
{\centering
\begingroup\setlength{\unitlength}{1pt}
\begin{picture}(394,115)
\sffamily\scriptsize
\color{deep!22}\linethickness{.34pt}
\polyline(24,58)(160,58)\polyline(92,5)(92,111)
\put(92,58){\circle{94}}
\polyline(192,3)(192,113)
\color{deep}\put(92,58){\circle*{2.4}}
\put(97,52){\makebox(0,0)[l]{$0$}}
\put(146,51){\makebox(0,0)[l]{$1$}}
\color{turn}\linethickness{1.15pt}
\polyline(139.000,58.000)(133.010,81.711)(115.809,99.354)(91.917,106.014)(67.797,99.717)(50.080,82.072)(43.630,57.883)(50.187,33.725)(68.002,16.230)(92.086,10.028)(115.903,16.724)
\polyline(115.903,16.724)(133.045,34.342)(138.983,58.000)
\put(139.000,58.000){\circle*{3.6}}
\put(133.010,81.711){\circle*{3.6}}
\put(115.809,99.354){\circle*{3.6}}
\put(91.917,106.014){\circle*{3.6}}
\put(67.797,99.717){\circle*{3.6}}
\put(50.080,82.072){\circle*{3.6}}
\put(43.630,57.883){\circle*{3.6}}
\put(50.187,33.725){\circle*{3.6}}
\put(68.002,16.230){\circle*{3.6}}
\put(92.086,10.028){\circle*{3.6}}
\put(115.903,16.724){\circle*{3.6}}
\put(133.045,34.342){\circle*{3.6}}
\put(139,58){\circle{8}}
\put(135.7,71){\polygon*(0,0)(-1.7,-5.6)(3.8,-4.2)}
\put(36,58){\makebox(0,0)[r]{$6$}}
\put(81,109){\makebox(0,0)[r]{$3$}}
\put(81,6){\makebox(0,0)[r]{$9$}}
\color{back}
\put(300,102){\makebox(0,0){First step}}
\polyline(224,87)(376,87)
\polygon*(376,87)(369,89.5)(369,84.5)
\put(224,87){\circle*{3.4}}
\put(376,87){\circle*{3.4}}
\put(224,78){\makebox(0,0){$0$}}
\put(376,78){\makebox(0,0){$1$}}
\put(300,60){\makebox(0,0){Return in 100 steps}}
\color{deep!23}\linethickness{.4pt}\polyline(224,15)(376,15)
\color{back}\linethickness{1.15pt}
\polyline(376.000,15.000)(374.463,15.988)(372.926,16.968)(371.390,17.936)(369.853,18.900)(368.317,19.825)(366.782,20.745)(365.246,21.648)(363.711,22.525)(362.176,23.374)(360.642,24.198)
\polyline(360.642,24.198)(359.109,24.970)(357.576,25.735)(356.043,26.487)(354.511,27.205)(352.979,27.905)(351.447,28.584)(349.916,29.247)(348.384,29.893)(346.853,30.534)(345.323,31.157)
\polyline(345.323,31.157)(343.792,31.759)(342.263,32.309)(340.734,32.844)(339.205,33.362)(337.676,33.858)(336.148,34.350)(334.620,34.814)(333.092,35.256)(331.565,35.654)(330.039,36.031)
\polyline(330.039,36.031)(328.512,36.400)(326.986,36.754)(325.460,37.090)(323.935,37.416)(322.410,37.690)(320.885,37.959)(319.361,38.221)(317.837,38.459)(316.313,38.678)(314.789,38.893)
\polyline(314.789,38.893)(313.266,39.090)(311.743,39.253)(310.220,39.409)(308.698,39.539)(307.176,39.643)(305.655,39.721)(304.134,39.779)(302.614,39.787)(301.094,39.773)(299.574,39.742)
\polyline(299.574,39.742)(298.055,39.690)(296.536,39.613)(295.018,39.526)(293.500,39.388)(291.983,39.243)(290.466,39.076)(288.949,38.906)(287.432,38.714)(285.915,38.515)(284.399,38.305)
\polyline(284.399,38.305)(282.883,38.083)(281.367,37.841)(279.851,37.588)(278.336,37.324)(276.821,37.017)(275.306,36.701)(273.792,36.375)(272.278,36.015)(270.764,35.648)(269.251,35.250)
\polyline(269.251,35.250)(267.739,34.809)(266.227,34.350)(264.715,33.868)(263.204,33.374)(261.692,32.870)(260.181,32.355)(258.670,31.822)(257.160,31.285)(255.649,30.728)(254.139,30.160)
\polyline(254.139,30.160)(252.629,29.584)(251.120,28.958)(249.611,28.322)(248.102,27.662)(246.593,26.991)(245.085,26.313)(243.577,25.604)(242.070,24.891)(240.562,24.171)(239.055,23.417)
\polyline(239.055,23.417)(237.548,22.656)(236.042,21.865)(234.535,21.069)(233.030,20.247)(231.524,19.420)(230.019,18.557)(228.514,17.689)(227.009,16.814)(225.504,15.916)(224.000,15.000)
\put(376.000,15.000){\circle*{3.2}}
\put(360.642,24.198){\circle*{3.2}}
\put(345.323,31.157){\circle*{3.2}}
\put(330.039,36.031){\circle*{3.2}}
\put(314.789,38.893){\circle*{3.2}}
\put(299.574,39.742){\circle*{3.2}}
\put(284.399,38.305){\circle*{3.2}}
\put(269.251,35.250){\circle*{3.2}}
\put(254.139,30.160){\circle*{3.2}}
\put(239.055,23.417){\circle*{3.2}}
\put(224.000,15.000){\circle*{3.2}}
\put(224,15){\circle{8}}
\put(300,39.8){\polygon*(-4,0)(3,2.7)(3,-2.7)}
\put(376,5){\makebox(0,0){$1$}}
\put(224,5){\makebox(0,0){$0$}}
\end{picture}\endgroup
\par}
{\footnotesize\noindent
\textbf{\color{turn}A.} Products $P_j$ in increasing prime order, with steps $3,6,9$ marked.
\textbf{\color{back}B.} Path of $(P_j-1)/p^s$, with the return shown separately at $80$ times the vertical scale.\par}

\smallskip
\noindent Each disk has one simple zero within $10^{-14}$ of the plotted parameter
(Section~\ref{sec:cert}).
\[
\begin{aligned}
 z_{\rm A}&=-0.094446244771864+0.262876388908195\ii,\\
 z_{\rm B}&=-0.999954101260384+0.682269523825246\ii .
\end{aligned}
\]
These examples establish feasibility. How small can $n$ be as the
disk shrinks towards the real axis?

\section{Two scales near the real axis}
When $s$ is real and negative, all values of $\sigma_s$ lie in $[1,\infty)$. For nonreal $s$ with $\Re s<-1$,
their closure contains a disk of positive radius about $1$.
Defant \cite[Theorem 3.1 and Question 4.1]{Defant} proved the disk
inclusion and recorded Kwon's question on the largest radius.
We give an asymptotic answer as the imaginary part tends to zero.

Let $\PP$ be a set of primes satisfying
$\pi_{\PP}(x)\sim\delta x/\log x$ with $\delta>0$. Denote by
$\clo_{\PP}(s)$ the closure of the values $\sigma_s(n)$ for integers
supported on $\PP$. For $a>1$, $b>0$, write $R_{\PP}(a,b)$ for the
largest $R$ with $\overline B(1,R)\subset\clo_{\PP}(-a+ib)$.
Put $L=\pi/b$ and $\lambda=a-1$.
\begin{theorem}\label{thm:disk}
For fixed $a>1$ as $b\downarrow0$,
\begin{equation}\label{eq:in}
 R_{\PP}(a,b)\sim
 \frac{\delta^a e^{a-1}}{[a(a-1)]^{a+1}}\,
 b L^{-a} e^{-a(a-1)L}.
\end{equation}
The same equivalent holds if one restricts the definition to squarefree
integers supported on $\PP$.
\end{theorem}

The first prime used in a product has its full weight. A projection
almost perpendicular to that prime forces cancellation by primes
about half a turn farther along the logarithmic spiral.
The least prime at the optimum has logarithm
$(a-1)L+\log L+O(1)$. A continuous range of weights is available
at the second scale, near $aL+\log L$. We realize its interior by
actual prime subsets.

A second question measures the arithmetic cost of returning to $1$.
Remove the two end divisors and set
\[
 D_n(s)=\sum_{\substack{d\mid n\\1<d<n}}d^s=\sigma_s(n)-1-n^s
 \qquad(n>1).
\]
For fixed $a>0$ write $s_0=-a+i\pi/L$ and
$B_L=\{s:|s-s_0|<L^{-3}\}$. Define $T_a(L)$ as the minimum of
$\log n$ over composite $n$ for which $D_n$ has a simple zero in
$B_L$. Define $T_a^{(1)}(L)$ by restricting the prime divisors to
$1\bmod4$. Let $Q_a(L)$ be the least prime $Q\equiv3\bmod4$
such that $D_{Q^2+4}$ has a simple zero there. Empty minima are
infinite.
\begin{theorem}\label{thm:zeros}
For every fixed $a>0$, as $L\to\infty$,
\[
 T_a(L)\sim T_a^{(1)}(L)\sim F_a(L),\qquad
 \log(Q_a(L)^2+4)\asymp_a F_a(L),
\]
where
\[
 F_a(L)=
 \begin{cases}
 \pi L e^{aL/2},&0<a<1,\\
 aL e^{aL},&a\ge1 .
 \end{cases}
\]
The lower bounds apply to every zero in $B_L$ of $D_n$ for composite
$n$, regardless of multiplicity.
\end{theorem}

Below $a=1$, the logarithm of the Euler product can make one turn
using primes with logarithms close to $L/2$. At $a=1$ the supply of
such primes becomes insufficient. We show that every return within
the relevant size bound must then have zero winding.

\subsection{The Gaussian specialization}
Let $\PP_1=\{p:p\equiv1\bmod4\}$. For $a>1$ we have
\begin{equation}\label{eq:norms}
 \overline{\{\sigma_s(Q^2+4):Q\text{ prime},\ Q\equiv3\bmod4\}}
       =\clo_{\PP_1}(s),\qquad s=-a+ib.
\end{equation}
All prime divisors of $Q^2+4$ split in $\Z[i]$. Conversely,
$x^2+4$ has two simple nonzero roots modulo each $p\in\PP_1$.
Root lifting and exclusion of the next lift prescribe any positive
valuation, and a nonzero nonroot prescribes valuation zero.
The Chinese remainder theorem and Dirichlet's theorem on primes
in progressions realize any finite list together with $Q\equiv3\bmod4$.
The omitted factors tend uniformly to one by absolute convergence.
This proves \eqref{eq:norms}, so the radius on this line has limiting ratio
$2^{-a}$ to the unrestricted one.

For the primitive Gaussian integer $\alpha=-2+iQ$, the norm identifies
ideal divisors of $(\alpha)$ with ordinary divisors of $Q^2+4$.
Indeed no conjugate pair divides $(\alpha)$, since it would divide
both coordinates. The neighboring point $\alpha+2=iQ$ is a Gaussian
prime. In the notation of \cite[Eq.~(1.3)]{Hao},
$(Q^2+4)^{it/2}B_{-2+iQ}(t)=D_{Q^2+4}(it)$. The support theorem there
concerns fixed compact sets in an open half-strip. Here the center
moves to its boundary for $0<a<1$, the disk shrinks, and we bound the
least admissible prime. For $a\ge1$ the finite sums still make sense
outside that half-strip.

\section{Logarithms and prime mass}
For $|z|<1$ let
$G_e(z)=\log(1-z^{e+1})-\log(1-z)$, with power series branches,
$e=0,1,\ldots,\infty$ and $z^{\infty+1}=0$.
Then $G_0=0$. For $s=-a+ib$, $v=\log p$, $e\ge1$, and real $\tau$,
\begin{equation}\label{eq:local}
 \begin{aligned}
 G_e(p^s)&=p^s+O_a(e^{-2av}),\\
 \left|\Im\{e^{-ib\tau}(G_e(p^s)-p^s)\}\right|
   &\ll_a |b|(v+|\tau|) e^{-2av}.
 \end{aligned}
\end{equation}
The power series coefficients have absolute value at most two.
Apply $|\sin t|\le|t|$ to each rotated term of degree at least two.
The constants are uniform for $a$ in compact subsets of $(0,\infty)$.

For $a>1$ the set $\clo_{\PP}(s)$ consists of all $\exp W$ with
$W=\sum_{p\in\PP}G_{e_p}(p^s)$ and independently chosen exponents,
including $\infty$. This follows by coordinatewise compactness,
absolute convergence and approximation by finite products.
Set
\[
 U=\lambda L+\log L,\quad V=U+L,\quad M=e^{-aU},
 \qquad C=\frac{\delta^a e^\lambda}{(a\lambda)^{a+1}}.
\]
In the variable $y=\log p-V$ the measures
\begin{equation}\label{eq:mass}
 \frac1M\sum_{p\in\PP}p^{-a}\delta_{\log p-V}
 \ \longrightarrow\ \frac{\delta}{a} e^{-\lambda y}\dd y
\end{equation}
converge weakly on bounded intervals, with $\delta_x$ a point mass.
Partial summation gives this from the prime-counting hypothesis
and $e^{-\lambda V}/(VM)=L/V\to1/a$.
For integers $j\ge0$ the mass of $[j,j+1]$ is $O_a(e^{-\lambda j})$
uniformly for large $L$. This also controls first moments on the right.

\section{A direction excluded by the least prime}
Fix $\eps>0$. We claim that for all sufficiently large $L$,
\[
 Z_L=\exp\{-i e^{ibU}(C+\eps)bM\}\notin\clo_{\PP}(s).
\]
Otherwise take a sequence of representations and let $u=\log p_0$
for the least prime with nonzero exponent. Then $u\to\infty$.
Indeed, if $p_0$ stays bounded along a subsequence, compactness at
$b=0$ and uniform tail convergence give a limiting product strictly
greater than one. Thus $W=o(1)$ and equals the displayed exponent
without any $2\pi i$ ambiguity.

Put $d=1/a$ and $x=u-U$. First suppose $x$ is bounded above.
In the projection $\Im(e^{-ib(u-d)}W)$ the linear terms up to
$\log p=u+L-d$ are nonnegative, and the first contributes
$e^{-au}\sin(bd)$. By \eqref{eq:local},
\begin{align}
 \frac{\Im(e^{-ib(u-d)}W)}{bM}
 &\ge e^{-ax}\left(\frac{\sin(bd)}b-o(1)\right)\notag\\
 &\quad-\frac1M\sum_{\substack{p\in\PP\\\log p\ge u+L-d}}
 p^{-a}(\log p-u-L+d).\label{eq:excl}
\end{align}
Indeed the total remainder divided by $be^{-au}$ is
$O_a((1+u)e^{-\lambda u})$ by summing over integers. The final
term in absolute value is $O_a(e^{-\lambda x})$ by unit intervals
starting at $u+L-d\ge L-d$. Hence $x\to-\infty$ is impossible.

For $x$ tending to a finite limit, denoted again by $x$, the left side
tends to $-C-\eps$, whereas \eqref{eq:mass} gives on the right
\[
 H(x)=d e^{-ax}-\frac{\delta}{a\lambda^2}e^{-\lambda(x-d)} .
\]
Since $H'(x)=e^{-ax}(e^{x-x_*}-1)$, its unique minimum is $-C$ at
$x_*=\log(a\lambda/\delta)-\lambda/a$. This is a contradiction.
If $x\to+\infty$, use the fixed reference $U+K-d$ in place of
$u-d$, with $K$ a large constant. All selected logarithms eventually
exceed $U+K$. Dropping the positive terms gives a lower limit at
least $-\delta e^{-\lambda(K-d)}/(a\lambda^2)$ by the same estimate.
Letting $K$ increase yields the last contradiction.
Since $|Z_L-1|\sim(C+\eps)bM$, this proves the required upper bound.

\section{Filling the disk with squarefree products}
\subsection{A continuous family with room to spare}
Use the real-linear map
\[
 \mathcal T(w)=
 \left(\frac{\Re(e^{-ibU}w)}M,\frac{\Im(e^{-ibU}w)}{bM}\right).
\]
Fix $0<\eps<C$. The images of the principal logarithms of
$|z-1|\le(C-\eps)bM$ lie within $o(1)$ of the segment
$\{(0,Y):-C+\eps\le Y\le C-\eps\}$.
Choose $p_0\in\PP$ with $\log p_0=U+x_*+o(1)$ using the
prime-counting hypothesis on each fixed short logarithmic interval.
Put $A=e^{-ax_*}$. Then $C=A/(a\lambda)$ and
$\mathcal T(G_1(p_0^s))\to(A,Ax_*)$.
At the second scale $\log p=V+y$ the relation $bL=\pi$ reverses the
direction. For a fixed bounded interval $[l,r]$, weighted sums of
$\mathcal T(G_1(p^s))$ with coefficients $f(y)\in[0,1]$ converge to
\begin{equation}\label{eq:vector}
 -\frac{\delta}{a}\int_l^r f(y)(1,y)e^{-\lambda y}\dd y
\end{equation}
for piecewise constant $f$ with finitely many jumps. This is
\eqref{eq:mass}, since the aggregate nonlinear error is
$O_{a,l,r}(e^{-aV}/b)$.

Set $y_*=\log(a\lambda/\delta)-1$. The limiting measure on
$[y_*,\infty)$ has mass $A$ and mean $y_*+1/\lambda$.
Also $x_*-y_*=1/a$. In the full-line version of \eqref{eq:vector}
take
\[
 f_h(y)=e^{-\lambda h}\one_{\{y\ge y_*-h\}}.
\]
This preserves mass and shifts the mean to the left by $h$.
Adding the first vector now gives $(0,-C+Ah)$.
The desired segment corresponds to
$\eps/A\le h\le(2C-\eps)/A$. On the two intervals
$[y_*+1,y_*+2]$ and $[y_*+3,y_*+4]$ the coefficients stay a fixed
distance from both endpoints of $[0,1]$. The two integral vectors
have different slopes. Varying these coefficients independently
therefore covers a disk of fixed positive radius around each target.
Indeed let $B$ have these two vectors as columns. We may vary each
coefficient by any amount up to
$\eta=\min\{e^{-\lambda(2C-\eps)/A},1-e^{-\lambda\eps/A}\}>0$
in either direction. The image of $[-\eta,\eta]^2$ contains a disk of
radius $\eta/\|B^{-1}\|$, independently of $h$.

Choose $l<y_*-(2C-\eps)/A$ and then $r>y_*+4$ sufficiently large.
Truncating on the right costs $O_a((1+r)e^{-\lambda r})$ in the
transformed coordinates. Reserve also the half-sum of all the actual
vectors beyond $r$ as a center. It has the same bound by
$|\sin(by)|/b\le y$ and the tail estimate after \eqref{eq:mass}. The nonlinear terms
in this transformed tail are
$O_a(b^{-1}e^{-a(V+r)}e^{-\lambda r})$ by \eqref{eq:local}.
Make the two errors together smaller than one quarter of the available
radius. On $[l,r]$ convergence for the moving lower endpoint is
uniform by subdivision into a finite mesh and the absence of atoms
in the limit. The two adjustable vectors converge to independent
vectors. Consequently for large $L$ every target logarithm is exactly
the first term plus a fractional sum on the main interval plus the
reserved center.

\subsection{Discrete correction}
Return to the original plane. In a finite fractional sum of vectors,
move three fractional coefficients along a linear dependence until
one hits zero or one. Repeating leaves at most two to round, with
error at most twice the largest norm. The main interval therefore
leaves error $O_{a,l}(e^{-aV})$.

Group the reserved primes into $w<\log p\le w+1$,
$w=V+r+j$, $j=0,1,\ldots$. The fractional sums in each group contain,
about their half-sum, a disk of radius
\begin{equation}\label{eq:repair}
 c_{a,\PP}\, b e^{-\lambda w}/w .
\end{equation}
Indeed, the vector sums from the first and last quarters each have
length $\asymp_{a,\PP}e^{-\lambda w}/w$ by the prime-counting hypothesis.
The directions of $G_1(p^s)$ differ from those of $p^s$ by
$O_a(e^{-aw})=o(b)$ uniformly. The two sums make an angle between
$b/3$ and $2b$. Varying both groups about coefficient $1/2$ gives
the asserted parallelogram inradius bound.
The preceding rounding error is $O_{a,l,r}(e^{-a(w-1)})$, whose
ratio to \eqref{eq:repair} is $O_{a,l,r,\PP}(we^{-w}/b)=o(1)$
uniformly in $j$, since $we^{-w}$ decreases for $w>1$.
Let $E_0$ be the fractional main sum minus its rounded sum.
If $c_j$ denotes the half-sum of block $j$, represent $c_j+E_j$
by a fractional sum in that block. Round to a subset sum $S_j$
and set $E_{j+1}=c_j+E_j-S_j$. Then $|E_{j+1}|\ll_a e^{-aw}$
and the ratio estimate permits the next step. After block $N$
the discrepancy from the full target is
$E_{N+1}+\sum_{j>N}c_j$, which tends to zero by absolute
convergence. This gives the exact target as a subseries. Its finite truncations correspond to squarefree
integers. This proves Theorem~\ref{thm:disk}.

\subsection{A fixed nonreal parameter}
For comparison keep $a>1,b>0$ fixed and let $R_{\PP,>y}$ denote
the radius with only primes $p>y$ available.
\begin{proposition}
With or without the squarefree restriction,
\[
 R_{\PP,>y}(a,b)\sim\frac{\delta y^{1-a}}{\log y}
 \min_{\phi\in\R}\int_0^\infty e^{-\lambda v}
                         \max\{\cos(bv-\phi),0\}\dd v.
\]
\end{proposition}
\begin{proof}
For the convex sum $\sum_{p\in\PP,\,p>y}[0,G_1(p^s)]$ let $\rho_y$
be the inradius at zero. In direction $b\log y+\phi$ the support
function is the sum of the positive parts of the projections.
Partial summation with $v=\log(p/y)$ gives the displayed equivalent
for $\rho_y$. Convergence after normalization is uniform in $\phi$
by the common Lipschitz bound and exponential tail decay.
The minimum is positive, already on a full turn $0\le v\le2\pi/b$.
All higher-power errors together are $O_a(y^{1-2a})$.

For each large $z$, the convex sum from $(z,e^{2\pi/b}z]$ thus contains
a disk about zero of radius $cz^{1-a}/\log z$ with fixed $c>0$.
Rounding costs $O_a(z^{-a})$, within the next full turn's radius.
Iterating realizes that disk by genuine subsums beyond $z$.
Choose $z>y$ so that $cz^{1-a}/\log z=10y^{-a}$.
Removing this tail from the original convex sum reduces each support
by $O_{a,b,\PP}(y^{-a})$. Its finite remainder contains a disk of
radius $\rho_y-O_{a,b,\PP}(y^{-a})$, and its rounding error is at most
$4y^{-a}$. The reserved tail corrects it. All logarithmic sums tend
uniformly to zero, so exponentiation and its local inverse preserve
the leading inradius.
\end{proof}

\section{The lower bound for the first zero}
Write $\gamma=a/2$ if $0<a<1$ and $\gamma=a$ otherwise.
We may assume $\log n\le C_0Le^{\gamma L}$ for a sufficiently
large fixed $C_0=C_0(a)$. Suppose $n$ is composite and $D_n(s)=0$
at $s=-A+iB\in B_L$. Put $\ell=\pi/B$. Then
\[
 A=a+O(L^{-3}),\qquad \ell=L+O(L^{-1}),\qquad
 A\ell=aL+O_a(L^{-1}).
\]
If $\log n<\ell$, all summands have positive imaginary part.
Thus $\log n\ge\ell$. For $q\mid n$ prime write
$g_q=G_{v_q(n)}(q^s)$. Since $\sigma_s(n)=1+n^s$,
\begin{equation}\label{eq:winding}
 \sum_{q\mid n}g_q=\Log(1+n^s)+2\pi i k,\qquad k\in\Z .
\end{equation}
The principal logarithm on the right is $O_a(e^{-A\ell})$.

\subsection{The cost of a nonzero turn}
For $a\ge1$ and $v=\log q\le3L/2$ we have
$q^{-A}\le(1+o(1))/q$ uniformly, including at $a=1$, since
$\exp((1-A)v)\le\exp(O(L^{-2}))$ on this interval.
By \eqref{eq:local}, $\Im g_q=q^{-A}\sin(Bv)+O_a(Bv q^{-2A})$.
Using $\sum_{q\le X}(\log q)/q\sim\log X$ and
$\sum_q(\log q)q^{-2A}=O(1)$ gives
\[
 \sum_{\substack{q\mid n\\v\le3L/2}}|\Im g_q|
 \le (1+o(1))B\,3L/2+O_a(B)=3\pi/2+o(1).
\]
The remaining prime divisors contribute
$O_a(Le^{aL}e^{-3AL/2})=o(1)$. Thus $k=0$ for $a\ge1$.

Suppose now $k\ne0$. Write $\eta=\operatorname{sgn} k$ and
$\Psi(z)=\eta\Im z-(A/B)\Re z$. Its value on the right side of
\eqref{eq:winding} is at least $2\pi-o(1)$. For $v\le\ell/3$
we have $\Psi(g_q)\le0$ for large $L$. Indeed $\cos(Bv)\ge1/2$
gives this for all large $q$ by \eqref{eq:local}. For the remaining
finitely many primes the real value at $B=0$ is at least
$\log(1+q^{-A})$, with bounded derivatives uniformly in the exponent.

When $v\ge\ell/3$, replacing $\Psi(g_q)$ by $\Psi(q^s)$ costs
$O_a(Le^{-2A\ell/3})=o(e^{-A\ell/2})$ per term. On
$\ell/3\le v\le\ell$ the larger value comes from $\eta=1$.
With $x=v-\ell/2$ this gives
\[
 \Psi(q^s)\le e^{-A\ell/2} f(x),\qquad
 f(x)=e^{-Ax}\left(\cos(Bx)+\frac AB\sin(Bx)\right).
\]
Since $f'(x)=-(B+A^2/B)e^{-Ax}\sin(Bx)$, the maximum on
$[-\ell/6,\ell/2]$ is $f(0)=1$. Fix $D>2/a$. For $x\le-D$
in this interval $f(x)\le f(-D)\to e^{aD}(1-aD)<0$.
For $v>\ell$ the linear term is $O_a(Le^{-A\ell})$.
Every positive contribution is therefore at most
$(1+o(1))e^{-A\ell/2}$ and requires $v\ge\ell/2-D$.
At least $(2\pi-o(1))e^{A\ell/2}$ distinct primes are necessary,
so $\log n\ge(\pi-o(1))Le^{aL/2}$.

\subsection{Cancellation without a turn}
Suppose $k=0$. Let $p$ be the least prime divisor of $n$ and
$u=\log p$. We first show $u\to\infty$.
For $v=\log q\le\ell$, $\Im g_q\ge0$. For large $q$ the terms
of degree at least two have total imaginary part bounded in absolute
value by $O_a(q^{-2A}\sin(Bv))$, using
$|\sin(jBv)|\le j\sin(Bv)$. For a bounded prime the derivative of
$\Im g_q$ at $B=0$ equals
\[
 v\,\frac{\sum_{j=1}^{e}j q^{-Aj}}{\sum_{j=0}^{e}q^{-Aj}},
 \qquad e=v_q(n).
\]
This is uniformly positive in $e$, with uniformly bounded second
derivative of $\Im g_q$. A bounded least prime would therefore
contribute at least a fixed positive multiple of $B$.

For $v>\ell$ the power series gives
$|\Im g_q|\ll_a B(v-\ell)e^{-Av}$.
When $a<1$ the size bound on $\log n$ gives a total $o(B)$.
For $a\ge1$, sum over unit intervals in $\ell<v\le\ell+\log L$.
There are $O(e^w/w)$ primes with logarithms in $(w,w+1]$, and
$(1-A)v\le O(L^{-2})$ in this range. The sum is
$O_a(B(\log L)^2/L)$. Farther out there are $O_a(e^{aL})$ prime
divisors by the size bound, with total contribution
$O_a(B(\log L)L^{-a})$. This proves $u\to\infty$ by \eqref{eq:winding}.

Set $d=1/A$, $w=u+\ell-d$ and $\Phi(z)=\Im(e^{-iB(u-d)}z)$.
Then $\Phi(g_p)=(d+o(1))Be^{-Au}$ by \eqref{eq:local}, whereas
\[
 |\Phi(\Log(1+n^s))|\ll_a B(\log n+u+1)n^{-A}=o(Be^{-Au})
\]
since $n\ge p^2$. For $u\le v\le w-1$ the angle $B(v-u+d)$
lies between $Bd$ and $\pi-B$. Its sine is $\gg_a B$, and
the error in \eqref{eq:local} is $o(Be^{-Av})$ uniformly for $v\ge u$.
These terms all have nonnegative projection.

For $v>w-1$ the linear term projects to $-e^{-Av}\sin(B(v-w))$.
Its negative part is at most $Be^{-Aw}\max_{r\ge0}r e^{-Ar}$.
The error is $o(Be^{-Aw})$ uniformly in that range. Hence
\[
 (-\Phi(g_q))_+\le Be^{-Aw}\left(\frac1{A\exp(1)}+o(1)\right),
 \qquad x_+=\max(x,0).
\]
Comparison with the first prime requires at least
$(dA\exp(1)+o(1))e^{A(\ell-d)}=(1-o(1))e^{A\ell}$ distinct primes with
$v>w-1$. This contradicts the size bound for $a<1$.
At $a=1$ each such prime contributes at least $L-O(1)$ to $\log n$.

For $a>1$, summing negative projections over all integers with
logarithm greater than $w-1$ gives the upper bound
$O_a(Be^{-(A-1)w})$. Indeed on $w+j<v\le w+j+1$, $j\ge0$,
the linear terms cost $O_a(B(j+1)e^{-(A-1)(w+j)})$, and the
combined errors cost $O_a(B(1+w)e^{-(2A-1)w})$.
Comparing with $Be^{-Au}$ gives $u\ge(A-1)\ell-O_a(1)$.
Thus $w-1\ge aL-O_a(1)$ for $a\ge1$. The prime count just proved
yields $\log n\ge(a-o(1))Le^{aL}$, completing the lower bound.

\section{Products with a simple zero}
Uniformly for $\log X\asymp_a L$, the interval $[X,X(1+L^{-5})]$
contains $(1+o(1))XL^{-5}/(2\log X)$ primes $1\bmod4$.
This follows by subtracting the fixed-modulus prime number theorem
with remainder at its endpoints \cite[Corollary 1.4 and Remark 1.5]{TZ}.
For modulus four the error in the logarithmically weighted count is
$O(Xe^{-c\sqrt{\log X}})=o(XL^{-5})$. Dividing by the common
asymptotic weight $\log X$ gives the stated count.
Write $s=s_0+z/L$ with $|z|\le1$.

For $0<a<1$ set $X=e^{L/2}$ and select the nearest integer to
$2\pi X^a$ distinct split primes from this interval. There are more
than enough since $a<1$. Their product $n$ satisfies
$\log n\sim\pi Le^{aL/2}$, and
$q^s=iX^{-a}e^{z/2}(1+O_a(L^{-5}))$ for each chosen prime.
The rounding and the aggregate quadratic error each cost $O_a(X^{-a})$.
Exponentiating the local logarithms gives
\begin{equation}\label{eq:firstmodel}
 D_n(s)=\exp(2\pi i e^{z/2})-1+O_a(L^{-5}).
\end{equation}

For $a\ge1$ put $W=L^{10}e^{(a-1)L}$ and choose a split prime
$p\in[W,2W]$ by the ordinary prime number theorem modulo four.
This step only needs $W\to\infty$, including when $a=1$ and $W=L^{10}$.
Set $X=pe^L$. Select the nearest integer to $e^{aL}$
split primes $q$ in the indicated short interval. The supply exceeds
the demand by a factor $\gg_a L^4$. For $n=p\prod q$ we have
$\log n\sim aLe^{aL}$ and $q^s=-p^se^{-aL}e^z(1+O_a(L^{-5}))$.
The logarithms sum to $p^s(1-e^z+O_a(L^{-5}))+O_a(|p^s|^2)$.
Since $|p^s|\ll_a L^{-10}$,
\begin{equation}\label{eq:secondmodel}
 p^{-s}D_n(s)=1-e^z+O_a(L^{-5}).
\end{equation}
In both cases the endpoint $n^s$ is negligible even after normalization.
The main terms vanish simply at zero with derivatives $\pi i$ and
$-1$, respectively. On $|z|=L^{-2}$ they have modulus $\gg L^{-2}$.
Rouch\'e's theorem gives exactly one zero counted with multiplicity
in the disk. This proves both equivalents of Theorem~\ref{thm:zeros}.
The expansions persist if the selected primes occur with higher
positive exponents, by the uniformity in \eqref{eq:local}.

\clearpage
\section{A prime on the Gaussian line}
We now impose $n=Q^2+4$. For reduced classes let
$\vartheta(X;m,r)=\sum_{Q\le X,\,Q\equiv r\bmod m}\log Q$,
where $Q$ runs over primes. For a sufficiently large fixed absolute
$H>24$, $X=m^H$ and all large $m$, we use
\begin{equation}\label{eq:ap}
 \vartheta(X;m,r)\gg X/\varphi(m),\qquad
 \vartheta(X;m',r')\ll X/\varphi(m')\quad(m\le m'\le m^2).
\end{equation}
The lower bound requires either absence of an exceptional real zero
for $m$ or $\chi(r)=-1$ for its character. The upper bound holds for
all reduced classes. In \cite[Corollary 1.4 and Remark 1.5]{TZ}
the main factor is $1$ or $1-\chi(r)X^{\beta-1}/\beta$, with
$\beta$ the exceptional zero. It is bounded above and is at least
one in the cases used for the lower bound. Since $X\ge(m')^{12}$
and $\log X/\log m'\ge H/2$, the relative error is bounded by
\[
 C_1\left(e^{-c_4 H/2}
   +\exp\left\{-c_4(\log X)^{3/5}/(\log\log X)^{1/5}\right\}\right)
\]
with absolute constants. Fix $H$ so the first contribution is less
than $1/4$, then take $m$ large enough for the second to be less than
$1/4$. The upper bound allows a different exceptional character for
each $m'$.

Put $Y=e^{\gamma L}$. Prepare two disjoint sets $E_1,E_2$ of primes
as in the preceding section. When $a<1$ the same short interval
supplies both. When $a\ge1$ choose their small primes respectively
in $[W,2W]$ and $[3W,4W]$. The two intervals for the other primes
are then disjoint. Define
\[
 m=4\prod_{\substack{q\ {\rm odd\ prime}\\q\le Y\ \text{or}\ q\in E_1\cup E_2}}q,
 \qquad \log m=(2+o(1))F_a(L).
\]
The latter equality follows since the primes up to $Y$ add at most
$O(Y)$, including any overlaps.

Choose the set $E$ to be imposed only after fixing $m$. An exceptional
character for $m$, if present, must have primitive conductor divisible
by some $\ell_0\ge7$ prime for all sufficiently large $L$. Otherwise
the conductor divides $60$ because $m/4$ is odd and squarefree.
For a character induced by $\chi^*$ of conductor $f$, the extra
Euler factors in
\[
 L(s,\chi)=L(s,\chi^*)\prod_{\ell\mid m,\ \ell\nmid f}
                 (1-\chi^*(\ell)\ell^{-s})
\]
are nonzero when $\Re s>0$. The finitely many corresponding
nonprincipal primitive real characters have $L$-functions nonvanishing
at one, whereas the exceptional interval in \cite{TZ} shrinks to one.
Choose a set omitting $\ell_0$, or either set in the absence of an
exceptional character. Require $r\equiv3\bmod4$ and
\[
 r^2+4\equiv0\pmod q\quad(q\in E),\qquad
 r(r^2+4)\not\equiv0\pmod q\quad(q\mid m,\ q>2,\ q\notin E).
\]
The second condition allows a class even at $q=3$. At $\ell_0$
each sign of the local quadratic character occurs on at least three
nonzero classes and at most two classes are excluded. Having fixed
the other components, choose this sign to obtain $\chi(r)=-1$.
The Chinese remainder theorem now gives a reduced class to which
the lower bound in \eqref{eq:ap} applies.

Give the primes $Q\le X$ in this class probability proportional to
$\log Q$. For $Y<q\le m$ with $q\nmid m$, divisibility of $Q^2+4$
by $q$ selects at most two reduced classes modulo $mq$. Equation
\eqref{eq:ap} gives probability $O(1/(q-1))$. There are at most
$O_H(1)$ distinct prime divisors exceeding $m$ since $Q^2+4\le2m^{2H}$.
Put $\eta=\min(a/2,1/2)$. Every extra prime divisor exceeds $Y$ and
is coprime to $m$. By averaging there is a prime $Q$ with
\[
 \sum_{\substack{q\mid Q^2+4\\q\notin E}}q^{-a+\eta}
 \ll_a \sum_{q>Y}q^{-1-a+\eta}+m^{-a+\eta}
 \ll_a Y^{-a+\eta}.
\]
The same choice of $Q$ works throughout $|z|\le1$, since
$q^{\Re s}\le q^{-a+\eta}$ for all large $L$. By \eqref{eq:local}
the extra logarithms have total absolute value $O_a(e^{-a^2L/4})$
if $a<1$. For $a\ge1$, use
$|p^{-s}|\le p^{a+1/L}\ll_a L^{10a}e^{a(a-1)L}$ to obtain
$O_a(L^{10a}e^{-aL/2})$ after division by $|p^s|$. Every prime of $E$ divides
$Q^2+4$, so its endpoint term remains negligible.
Equations \eqref{eq:firstmodel} and \eqref{eq:secondmodel} apply in
their respective ranges with unchanged error orders. Rouch\'e's
theorem again gives a simple zero. Finally,
$\log(Q^2+4)\le2H\log m+O(1)\ll_a F_a(L)$. The lower bound follows
from $T_a(L)$, since a prime $n$ gives $D_n\equiv0$ and has no
simple zero. This completes the proof of Theorem~\ref{thm:zeros}.

\section{Verification of the two opening examples}\label{sec:cert}
For the squarefree integers on the first page, put $k=1$ in A and
$k=0$ in B. Define
\[
 H_k(s)=\sum_{q\mid n,\ q\ {\rm prime}}\Log(1+q^s)
       -\Log(1+n^s)-2\pi\ii k.
\]
The arguments of all principal logarithms have positive real part when
$\Re s<0$. In that half-plane
$D_n(s)=(1+n^s)(\exp H_k(s)-1)$.
For a closed disk of center $w$ and radius $R$ with $\Re w+R<0$,
write $\rho_d=d^{\Re w+R}$. Differentiating twice gives
\[
 \sup_{|s-w|\le R}|H_k''(s)|\le M_w(R)
 =\sum_{d\in\{q\ {\rm prime}:q\mid n\}\cup\{n\}}
        \frac{(\log d)^2\rho_d}{(1-\rho_d)^2}.
\]
Set $U=|H_k'(w)|R$ and $E=|H_k(w)|+M_w(R)R^2/2$.
If $E<U$ then on the boundary the linear term $H'_k(w)(s-w)$
dominates the rest of the Taylor expansion. Rouch\'e's theorem gives
one zero counted with multiplicity. If also $U+E<2\pi$, the only
possible multiple of $2\pi\ii$ taken by $H_k$ on the disk is zero.
Consequently $D_n$ has exactly the same zero there, with multiplicity one.

The following outward bounds use $R=L^{-3}$ at $c$ and $R=10^{-14}$
at $z_{\rm A},z_{\rm B}$. The last column bounds $U+E$ on the closed disk.
\[
\begin{array}{clccc}
\toprule
 &w & \text{Upper bound for } E & \text{Lower bound for } U & \text{Upper bound for } U+E \\
\midrule
 {\rm A}&c& 8.3\cdot10^{-4}&2.5\cdot10^{-2}&0.027\\
 {\rm A}&z_{\rm A}&1.9\cdot10^{-14}&4.3\cdot10^{-13}&4.6\cdot10^{-13}\\
 {\rm B}&c&1.1\cdot10^{-5}&4.6\cdot10^{-5}&5.8\cdot10^{-5}\\
 {\rm B}&z_{\rm B}&1.3\cdot10^{-18}&4.5\cdot10^{-17}&4.7\cdot10^{-17}\\
\bottomrule
\end{array}
\]
In each case $|z-c|+10^{-14}<L^{-3}$, so the two disks for that
example isolate the same zero. The program \texttt{anc/verify.py}
enumerates the prime factors by trial division and uses 192-bit ball
arithmetic in Arb \cite{Arb} through \texttt{python-flint} to check
the inequalities. The programs \texttt{paths.py} and
\texttt{constants.py} reproduce the opening plots and check the
inradius calculation at eight parameter pairs. The directory
\texttt{anc/} includes instructions and all three output logs.

\clearpage
\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers and the study of divisor sums. He selected the two contrasting examples for the opening of this paper and requested the proof review, verification programs and logs.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, the two size regimes for simple zeros, proof review, numerical verification, figures and drafting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.


\begin{thebibliography}{9}
\bibitem{Defant}
C. Defant, \emph{Connected components of complex divisor functions},
J. Number Theory \textbf{190} (2018), 56--71.
\href{https://arxiv.org/abs/1711.04244}{arXiv:1711.04244}.
\bibitem{Hao}
R. Hao, \emph{Joint limits of Gaussian divisor phases and an obstruction
to simultaneous root covers}, Complex Geometry of Integers XXXII,
\href{https://hexagonmath.org/abs/2612.12434v1}{Hexagon 2612.12434v1} (2026).
\bibitem{Arb}
F. Johansson, \emph{Arb: Efficient arbitrary-precision midpoint-radius
interval arithmetic}, IEEE Trans. Comput. \textbf{66} (2017), 1281--1292.
\href{https://doi.org/10.1109/TC.2017.2690633}{doi:10.1109/TC.2017.2690633}.
\bibitem{TZ}
J. Thorner and A. Zaman, \emph{Refinements to the prime number theorem
for arithmetic progressions}, Math. Z. \textbf{306} (2024), Paper No.~54.
\href{https://arxiv.org/abs/2108.10878}{arXiv:2108.10878}.
\end{thebibliography}
\end{document}